\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\begin{document}

\title[The irrationality exponent of $\sum 1/L_{2^n}$]{The irrationality exponent of $\sum_{n\ge0}1/L_{2^n}$}

\author{Shawn Krisman}


\begin{abstract}
Let $L_n$ be the Lucas numbers. We prove that the irrationality exponent of $\sum_{n\ge0}1/L_{2^n}$ is equal to $2$. More
generally, for every integer $t$ with $|t|\ge3$ the number $\sum_{m\ge0}1/x_m$, where $x_0=t$ and
$x_{m+1}=x_m^2-2$, has irrationality exponent~$2$; consequently $\sum_n 1/V_{k2^n}$ has irrationality exponent $2$
for the companion Lucas sequence $V_n=\varepsilon^n+\bar\varepsilon^n$ of every real quadratic unit $\varepsilon$. The
irrationality of these numbers is classical (Andr\'e-Jeannin, Duverney); the new statement is the exact value of the
exponent. The number $\sum_n1/L_{2^n}-1$ is the value of the paperfolding Mahler function at the quadratic unit
$\varphi^{-2}$; the key observation is that the substitution $w=z+1/z$ turns it into the value of a Laurent series in
$1/w$ with integer coefficients at the integer point $w=3$, to which the Hankel--Pad\'e method of Bugeaud, Han, Wen and
Yao adapts.
The Hankel determinants of this Laurent series are all odd, because modulo~$2$ it becomes a quadratic power series over
$\FF_2$ whose continued fraction has all partial quotients of degree one. We also bound the irrationality exponent at
rational points $a/s$.
\end{abstract}

\maketitle

\section{Introduction}

The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the supremum of the real numbers $\mu$ for which
$|\xi-a/b|<b^{-\mu}$ has infinitely many solutions $a/b\in\QQ$, $b\ge1$. Irrational numbers have $\mu\ge2$, almost all
real numbers and all algebraic irrationals have $\mu=2$, but exact values for explicit transcendental numbers are rare.

Let $F_n$ and $L_n$ be the Fibonacci and Lucas numbers. The series $\sum_{n\ge0}1/F_{2^n}=(7-\sqrt5)/2$ is algebraic
(Lucas; see \cite[\S2.1]{Du01}), so for it $\mu=2$ by Roth's theorem. Its companion
\[
S:=\sum_{n\ge0}\frac1{L_{2^n}}=1+\frac13+\frac17+\frac1{47}+\frac1{2207}+\cdots=1.4979203809990627198\ldots
\]
behaves differently. Badea proved that $S$ is irrational \cite{Bad87}, Andr\'e-Jeannin that $S\notin\QQ(\sqrt5)$
\cite{AJ91}, and Bundschuh and Peth\H{o} that $S$ is transcendental \cite{BP87}. Duverney \cite{Du01} (see also
\cite{Du99}) gave explicit finite irrationality measures for a class of fast converging series containing $S$; the
exponents obtained there are of size $20$, or $9$ by the method of \cite{Du99} (see \cite[Remark~3.1]{Du01}). We
determine $\mu(S)$.

\begin{theorem}\label{thm:S}
$\mu\bigl(\sum_{n\ge0}1/L_{2^n}\bigr)=2$.
\end{theorem}

Since $L_{2^{n+1}}=L_{2^n}^2-2$ for $n\ge1$, Theorem~\ref{thm:S} is the case $t=3$ of the following statement.

\begin{theorem}\label{thm:G}
Let $t\in\ZZ$ with $|t|\ge3$, and let $x_0=t$, $x_{m+1}=x_m^2-2$. Then $G(t):=\sum_{m\ge0}1/x_m$ is irrational and
$\mu(G(t))=2$.
\end{theorem}

\begin{corollary}\label{cor:units}
Let $\varepsilon\ne\pm1$ be a real quadratic unit with conjugate $\bar\varepsilon$, and $V_n=\varepsilon^n+\bar\varepsilon^n$.
For every integer $k\ge1$ the number $\sum_{n\ge0}1/V_{k2^n}$ has irrationality exponent $2$.
\end{corollary}

\begin{theorem}\label{thm:rational}
Let $t=a/s$ with $\gcd(a,s)=1$, $s\ge1$, $|t|>2$, and let $X>1$ satisfy $X+X^{-1}=|t|$. If $X>s$ $($equivalently
$|a|\ge s^2+2$ when $s\ge2)$, then $G(t)=\sum_m 1/x_m$ $($same recursion, $x_0=t)$ is irrational and
\[
\mu(G(t))\le\frac{2\log X}{\log X-\log s}.
\]
\end{theorem}

For instance $\mu(G(7/2))\le4.9771$. For $s=1$ Theorem~\ref{thm:rational} reduces to Theorem~\ref{thm:G}.

The irrationality statements for integer $t$ are not new. Andr\'e-Jeannin \cite{AJ91} proved, for the companion
sequence $V_n$ of any recurrence $w_n=pw_{n-1}-qw_{n-2}$ with $p\ge1$, $q\ne0$ and $p^2-4q>0$, that
$\sum_n1/V_{2^n}$ (and more generally the corresponding sums along $r\cdot2^n$, also with signs) is irrational, together
with linear independence statements over $\QQ$. With $q=1$ and $p=t$ this is the irrationality of $G(t)$ for integers
$t\ge3$, and it covers the numbers in Corollary~\ref{cor:units}. The irrationality of $G(t)$ also follows from
Duverney's criterion \cite[Corollary~3.2]{Du01}, since $\sum_m|x_{m+1}/x_m^2-1|<\infty$ and $x_{m+1}\ne x_m^2-x_m+1$.
What is new in Theorem~\ref{thm:G} and Corollary~\ref{cor:units} is the value $\mu=2$. For rational $t=a/s$ with
$s\ge2$ we have not found the irrationality of $G(t)$ in the literature; it does not seem to follow from
\cite[Corollary~3.4]{Du01}, because $1/x_m$ has numerator $s^{2^m}$, whose logarithm is not $o(2^m)$.

\subsection*{Context and method}
Bugeaud \cite{Bug11} introduced the Hankel--Pad\'e method and used it to show that the Thue--Morse--Mahler numbers have
irrationality exponent~$2$. Exact exponents of some automatic numbers were known before: the Kmo\v{s}ek--Shallit numbers
$\sum_n b^{-2^n}$ \cite{Km79,Sh79} have bounded partial quotients, hence $\mu=2$, and Bugeaud \cite{Bug08} constructed
automatic numbers with any prescribed rational irrationality exponent. Coons \cite{Co13,Co15} and Guo, Wen and Wu
\cite{GWW14} applied the method to the sum of the reciprocals of the Fermat numbers and to the regular paperfolding
numbers, and Bugeaud, Han, Wen and Yao gave a general theorem \cite[Theorem~4.1]{BHWY16}: let $d\ge2$, let
$f(z)=\sum_{j\ge0}c_jz^j\in\ZZ[[z]]$ converge in the unit disc and satisfy
$f(z)=\frac{A(z)}{B(z)}+\frac{C(z)}{D(z)}f(z^d)$ with $A,B,C,D\in\ZZ[z]$, and let $b\ge2$ be an integer with
$B(b^{-d^m})C(b^{-d^m})D(b^{-d^m})\ne0$ for all $m\ge0$. If $H_{n_i}(f)=\det(c_{k+l})_{0\le k,l<n_i}\ne0$ along an
increasing sequence $(n_i)$ with $\limsup n_{i+1}/n_i=\vartheta$, then $f(1/b)$ is transcendental and
\[
\mu(f(1/b))\le(1+\vartheta)\min\{\vartheta^2,d\};
\]
in particular $\mu(f(1/b))=2$ if $\vartheta=1$. (Their Hankel determinants start at $c_0$; ours, defined below, start
at $c_1$, because our series has no constant term.) Badziahin \cite{Bdz19} studied the continued fractions of Mahler
products $\prod_t P(x^{-d^t})$ and obtained $\mu=2$ (and, for $d=3$, examples with $\mu>2$) at integer points; in
\cite{Bdz19b} he computed the exact exponent of Mahler numbers $f(b)$ from the continued fraction of $f$. Duverney and
Shiokawa \cite{DS20} (see also \cite{Shi18}) computed exponents of Cahen-type alternating series; for example
$\mu\bigl(\sum_{n\ge0}(-4)^n/(L_{2^{n+1}}-2)\bigr)=3$.

The closest result we know is due to Duverney, Kurosawa and Shiokawa \cite{DKS20} (announced in \cite{DKS19}). For
rational numbers $x_n>1$ with $x_{n+1}\ge x_n^2$ for all large $n$, and signs $\varepsilon_n\in\{-1,1\}$, they prove
$\mu(\sum_n\varepsilon_n/x_n)=\limsup_n\log x_{n+1}/\log x_n$, under a growth condition on the denominators of the ratios
$x_{n+1}/x_n^2$: in the form stated in \cite{DKS19}, $z_{n+1}=x_{n+1}/x_n^2\ge1$ for large $n$, and
$\log\delta_{n+1}=o(\log x_n)$, where $\delta_1=\operatorname{den}z_1$ and
$\delta_{n+1}=\delta_n^2\operatorname{den}z_{n+1}$. Our sequence $x_{m+1}=x_m^2-2$ violates both conditions:
$x_{m+1}/x_m^2=1-2/x_m^2<1$, and this ratio has denominator at least $x_m^2/2$. Duverney \cite{Du24} treats
$u_{n+1}=\alpha u_n^2+O(u_n^\gamma)$, which includes our sequence, and gives necessary and sufficient conditions for
$\sum r_n/u_n$ to be rational and an upper bound for its irrationality exponent otherwise. According to the zbMATH
review (Zbl 1552.11074; we have not been able to consult the full text) that bound is $8/\min(1,2-\gamma)+1$, which
gives $\mu(G(t))\le 9$ for integer $t\ge 3$, the same value as \cite[Remark~3.1]{Du01}; it does not apply to
rational $t=a/s$ with $s\ge 2$, since there the numerators $s^{2^m}$ are not $\exp(o(2^m))$.

None of the results above gives $\mu(S)=2$. The identity
$S-1=\sum_{m\ge0}\varphi^{-2^{m+1}}/(1+\varphi^{-2^{m+2}})$ exhibits $S-1$ as the value at the quadratic unit $z=\varphi^{-2}$ of the paperfolding function
\[
\mathrm{PF}(z)=\sum_{m\ge0}\frac{z^{2^m}}{1+z^{2^{m+1}}}=\sum_{k\ge1}\chi_{-4}(k')z^k\qquad(k'=\text{odd part of }k),
\]
whereas \cite{BHWY16} needs the point $1/b$. Our starting point is the reciprocity $\mathrm{PF}(1/z)=\mathrm{PF}(z)$:
each term equals $1/(z^{2^m}+z^{-2^m})$, so
\begin{equation}\label{eq:descent}
\mathrm{PF}(z)=G\Bigl(z+\frac1z\Bigr),\qquad G(w)=\sum_{m\ge0}\frac1{D_{2^m}(w)},
\end{equation}
where $D_n(z+1/z)=z^n+z^{-n}$ are the Dickson (normalised Chebyshev) polynomials. The \emph{trace descent}
\eqref{eq:descent} moves the quadratic point $\varphi^{-2}$ to the integer $w=\varphi^2+\varphi^{-2}=3$. The function $G$
is a Laurent series in $1/w$ with integer coefficients and satisfies the Chebyshev--Mahler equation
$G(w)=1/w+G(w^2-2)$. It is not an instance of \cite[Theorem~4.1]{BHWY16} (the map is $w\mapsto w^2-2$, not
$z\mapsto z^d$), but the Pad\'e doubling of \cite[\S4]{BHWY16} transfers with $D_{2^j}$ in place of $z^{d^j}$.
The arithmetic input is:

\begin{lemma}[Lemma H]\label{lem:H}
All Hankel determinants $H_e=\det(c_{i+j+1})_{0\le i,j<e}$ of $G(w)=\sum_{k\ge1}c_kw^{-k}$ are odd.
\end{lemma}

Modulo $2$, $G$ becomes $\sum_m x^{-2^m}\in\FF_2((x^{-1}))$, a root of $y^2+y=1/x$, whose continued fraction is
$[0;x+1,x,x,\ldots]$ with all partial quotients of degree~$1$; this forces every Hankel determinant to be non-zero
mod~$2$ (Section~\ref{sec:H}). Since a Laurent series $\sum_{k\ge1}c_kw^{-k}$ over $\QQ$ has all Hankel determinants
non-zero exactly when its continued fraction over $\QQ((w^{-1}))$ has all partial quotients of degree~$1$,
Lemma~\ref{lem:H} says that the continued fraction of $G$ over $\QQ((1/w))$ has only partial quotients of degree~$1$. In
particular $G$ is badly approximable in the sense of Badziahin \cite{Bdz19,Bdz19b}; for the Mahler products $g$
studied in \cite{Bdz19} (with $x\mapsto x^d$), this property is equivalent to $\mu(g(b))=2$ at integer points $b$
\cite[Theorem~4]{Bdz19}. With
$\vartheta=1$ the doubling then gives $\mu=2$. The proof is a short adaptation of
\cite{BHWY16} once \eqref{eq:descent} is seen; we give it in full, with a self-contained criterion
(Lemma~\ref{lem:A}) in place of \cite[Lemma~4.1]{AR09}.

\section{The function $G$}

For $n\ge1$ let $D_n\in\ZZ[w]$ be the monic polynomial of degree $n$ with $D_n(Z+Z^{-1})=Z^n+Z^{-n}$. Then $D_1=w$,
$D_{2n}=D_n^2-2$, so $D_{2^{m}}\circ D_2=D_{2^{m+1}}$; $D_{2^m}$ is even for $m\ge1$; and every zero of $D_n$ lies in
$[-2,2]$, since $Z^{2n}=-1$ forces $|Z|=1$. The map $Z\mapsto Z+Z^{-1}$ is a bijection from $\{|Z|>1\}$ onto
$\CC\setminus[-2,2]$.

\begin{lemma}\label{lem:G}
\begin{enumerate}
\item $G(w)=\sum_{m\ge0}1/D_{2^m}(w)$ is analytic on $\CC\setminus[-2,2]$ and $G(w)=\sum_{k\ge1}c_kw^{-k}$ for $|w|>2$,
with $c_k\in\ZZ$.
\item $G(w)=1/w+G(w^2-2)$ and $G(-w)=G(w)-2/w$ on $\CC\setminus[-2,2]$.
\item $c_k\equiv1\pmod 2$ if $k$ is a power of $2$, and $c_k\equiv0\pmod2$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
For $w=Z+Z^{-1}$, $|Z|>1$, we have $|D_{2^m}(w)|\ge|Z|^{2^m}-1$, which gives locally uniform convergence and $G(w)\to0$
as $w\to\infty$. Put $E_m(u)=u^{2^m}D_{2^m}(1/u)\in\ZZ[u]$. Then $E_0=1$, $E_{m+1}=E_m^2-2u^{2^{m+1}}$, so $E_m(0)=1$
and $E_m\equiv1\pmod{2\ZZ[u]}$; $E_m$ has no zero in $|u|<\frac12$. Hence $u^{2^m}/E_m(u)\in u^{2^m}\ZZ[[u]]$ is analytic
on $|u|<\frac12$, the series $g(u)=G(1/u)=\sum_mu^{2^m}/E_m(u)$ converges uniformly on compact subsets there, and its
Taylor coefficients are finite sums of integers. Writing $E_m=1+2F$ gives $1/E_m=\sum_j(-2F)^j\equiv1\pmod 2$, whence
(3). Part (2) follows from $D_{2^m}(w^2-2)=D_{2^{m+1}}(w)$ and the parity of $D_{2^m}$.
\end{proof}

The first coefficients are $c_1,\dots,c_{10}=1,1,0,3,0,8,0,23,0,72$.

\section{Lemma H}\label{sec:H}

We work in $\FF_2((x^{-1}))$ with $\deg$ denoting the largest exponent with non-zero coefficient ($\deg0=-\infty$).

\begin{lemma}\label{lem:best}
Let $K$ be a field, $f\in K((x^{-1}))$, and $P_n,Q_n\in K[x]$ $(n\ge0)$ with $\deg Q_n=n$,
$Q_nP_{n+1}-P_nQ_{n+1}=\pm1$ and $\deg(Q_nf-P_n)=-(n+1)$ for all $n$. If $P,Q\in K[x]$, $Q\ne0$ and $\deg Q\le n$, then
$\deg(Qf-P)\ge-(n+1)$; in particular $Qf\ne P$.
\end{lemma}

\begin{proof}
By the determinant condition there are $\alpha,\beta\in K[x]$ with $Q=\alpha Q_n+\beta Q_{n+1}$, $P=\alpha P_n+\beta
P_{n+1}$, so $Qf-P=\alpha(Q_nf-P_n)+\beta(Q_{n+1}f-P_{n+1})$. If $\alpha=0$ then $\deg Q\ge n+1$, which is excluded. If
$\beta=0$ then $\deg(Qf-P)=\deg\alpha-(n+1)\ge-(n+1)$. If $\alpha\beta\ne0$, then $\deg(\beta Q_{n+1})>\deg Q$ forces
$\deg\alpha=\deg\beta+1$; the two summands have the distinct degrees $\deg\beta-n$ and $\deg\beta-n-2$, so
$\deg(Qf-P)=\deg\beta-n\ge-n$.
\end{proof}

Lemma~\ref{lem:best} applies to all pairs $(P,Q)$, coprime or not; no reduction by $\gcd(P,Q)$ is needed. (For the
classical formulation with reduced fractions, write $P=hP'$, $Q=hQ'$ with $h=\gcd(P,Q)$ and note
$\deg(Qf-P)=\deg h+\deg(Q'f-P')$.)

\begin{proof}[Proof of Lemma~\ref{lem:H}]
By Lemma~\ref{lem:G}(3), $H_e\equiv\Gamma_e:=\det(\gamma_{i+j+1})_{0\le i,j<e}\pmod 2$, where $\gamma_k=1$ if $k$ is a
power of $2$ and $\gamma_k=0$ otherwise. Let $f=\sum_{k\ge1}\gamma_kx^{-k}=\sum_{m\ge0}x^{-2^m}\in\FF_2((x^{-1}))$. In
characteristic $2$, $f^2=f+x^{-1}$.

The map $T(\zeta)=x+1/\zeta$ maps the disc $\{\zeta:\deg(\zeta-x)\le-1\}$ into itself (there $\deg\zeta=1$, so
$\deg(1/\zeta)=-1$), and it is a contraction there, by the factor $|x|^{-2}$, since
$1/\zeta-1/\zeta'=(\zeta'-\zeta)/(\zeta\zeta')$. So it has a fixed point $z$; thus $\deg z=1$ and $z^2=xz+1$. Put $Y=1/(x+1+1/z)=z/\Delta$, $\Delta=(x+1)z+1$. Then
$z^2+z\Delta=z(xz+1)=z^3$ and $\Delta^2=(x^2+1)(xz+1)+1=(x^3+x)z+x^2=xz^3$, so $Y^2+Y=z^3/\Delta^2=1/x$. The roots of
$U^2+U=1/x$ are $f$ and $f+1$; since $\deg Y=-1$ and $\deg(f+1)=0$, we get $f=Y$, i.e.
\[
f=[0;\,x+1,\,x,\,x,\,x,\ldots].
\]
Let $a_1=x+1$, $a_n=x$ $(n\ge2)$, and let $P_n,Q_n$ be the convergents ($P_{-1}=1,P_0=0,Q_{-1}=0,Q_0=1$,
$P_n=a_nP_{n-1}+P_{n-2}$, $Q_n=a_nQ_{n-1}+Q_{n-2}$). With $f_1=x+1+1/z$ and $f_n=z$ $(n\ge2)$ one has
$f=(P_nf_{n+1}+P_{n-1})/(Q_nf_{n+1}+Q_{n-1})$, $Q_nP_{n-1}-P_nQ_{n-1}=(-1)^n$ and $\deg Q_n=n$, hence
$Q_nf-P_n=(-1)^n/(Q_nf_{n+1}+Q_{n-1})$ has degree $-(n+1)$. Thus Lemma~\ref{lem:best} applies.

Suppose $\Gamma_e=0$. Then some non-zero $(q_0,\dots,q_{e-1})\in\FF_2^e$ satisfies $\sum_iq_i\gamma_{i+j}=0$ for
$1\le j\le e$. For $Q=\sum_iq_ix^i$ the coefficient of $x^{-j}$ in $Qf$ is $\sum_iq_i\gamma_{i+j}$, so with $P$ the
polynomial part of $Qf$ we get $\deg(Qf-P)\le-(e+1)$, while $\deg Q\le e-1$. This contradicts Lemma~\ref{lem:best} with
$n=e-1$. Hence $\Gamma_e=1$ and $H_e$ is odd.
\end{proof}

\begin{remark}
In the variable $z$ the paperfolding series $\mathrm{PF}$ is $\equiv z/(1-z)\pmod 2$, so its Hankel determinants, normalised as in
Lemma~\ref{lem:H}, are even for $e\ge2$ (for the $0/1$ regular paperfolding sequence they are periodic modulo~$2$ \cite{GWW14}); it is the
descent to $w$ that produces the clean statement of Lemma~\ref{lem:H}. Computation shows
$H_1,\dots,H_{10}=1,-1,-9,1,25,-81,-529,1,1089,-625$, and all values of $|H_e|$ computed ($e\le120$) are perfect squares;
we do not use or prove this.
\end{remark}

\section{Pad\'e approximants and doubling}

Fix $e\ge1$ and let $q^{(e)}(w)=\sum_{i=0}^e\eta_iw^i$ be the $(e+1)\times(e+1)$ determinant whose first $e$ rows are
$(c_{i+j})_{0\le i\le e}$, $j=1,\dots,e$, and whose last row is $(1,w,\dots,w^e)$. Let $p^{(e)}$ be the polynomial part
of $q^{(e)}G$, i.e.\ $p^{(e)}(w)=\sum_{m<e}\bigl(\sum_{i>m}\eta_ic_{i-m}\bigr)w^m$, and $R^{(e)}=q^{(e)}G-p^{(e)}$.

\begin{lemma}\label{lem:pade}
$q^{(e)},p^{(e)}\in\ZZ[w]$, $\eta_e=H_e$, and $R^{(e)}(w)=\sum_{j\ge e+1}\rho_jw^{-j}$ for $|w|>2$ with $\rho_{e+1}=H_{e+1}$.
\end{lemma}

\begin{proof}
The cofactor of $w^e$ is $H_e$. The coefficient of $w^{-j}$ in $q^{(e)}G$ is $\sum_i\eta_ic_{i+j}$, the determinant with
last row replaced by $(c_{i+j})_i$; it vanishes for $1\le j\le e$ (repeated row) and equals $H_{e+1}$ for $j=e+1$.
\end{proof}

Put $D(w)=w^2-2$ and define $q_0=q^{(e)}$, $p_0=p^{(e)}$,
\[
q_{k+1}(w)=w\,q_k(D(w)),\qquad p_{k+1}(w)=w\,p_k(D(w))+q_k(D(w)),
\]
and $R_k=q_kG-p_k$.

\begin{lemma}\label{lem:double}
Let $N=2^k(e+1)$ and $\Pi_k=\prod_{j<k}D_{2^j}$. Then $q_k,p_k\in\ZZ[w]$, $\deg q_k=N-1$, $\deg p_k\le N-2$,
$q_k=\Pi_k\cdot q^{(e)}\circ D_{2^k}$ and $R_k=\Pi_k\cdot R^{(e)}\circ D_{2^k}$ on $\CC\setminus[-2,2]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:G}(2), $R_{k+1}(w)=wq_k(D)\bigl(\tfrac1w+G(D)\bigr)-wp_k(D)-q_k(D)=w\,R_k(D(w))$; induct, using
$D^{\circ j}=D_{2^j}$. The degree bounds follow from $\deg\Pi_k=2^k-1$.
\end{proof}

Let $t>2$ be real, $X>1$ with $X+X^{-1}=t$, $\kappa_X=(1-X^{-2})^{-1}$, and $y_k=D_{2^k}(t)=X^{2^k}+X^{-2^k}$. From
$(X-X^{-1})\Pi_k(t)=X^{2^k}-X^{-2^k}$,
\begin{equation}\label{eq:Pi}
X^{2^k-1}\le\Pi_k(t)\le\kappa_XX^{2^k-1},\qquad X^{2^k}\le y_k\le2X^{2^k}.
\end{equation}
Let $M_e=\max_{|w|=5/2}|R^{(e)}(w)|$, so that $|\rho_j|\le M_e(5/2)^j$ by Cauchy's estimate.
Put
\[
Y_e=\max\Bigl(3,\ \frac{2}{|H_e|}\sum_{i<e}|\eta_i|\Bigr),\qquad Y'_e=\max\Bigl(3,\ \frac{12M_e(5/2)^{e+2}}{|H_{e+1}|}\Bigr),
\]
and let $k_e=k_e(X)$ be the least $k\ge0$ with $X^{2^k}\ge\max(Y_e,Y'_e)$.

\begin{lemma}\label{lem:bounds}
For $k\ge k_e$ and $N=2^k(e+1)$,
\begin{align*}
\tfrac12|H_e|X^{N-1}&\le|q_k(t)|\le2^{e+1}\kappa_X|H_e|X^{N-1},\\
2^{-e-2}|H_{e+1}|X^{-2^ke-1}&\le|R_k(t)|\le6\kappa_XM_e(5/2)^{e+1}X^{-2^ke-1}.
\end{align*}
\end{lemma}

\begin{proof}
For real $y\ge3$, summing the Cauchy bounds gives $|R^{(e)}(y)|\le6M_e(5/2)^{e+1}y^{-e-1}$ and
$|R^{(e)}(y)-H_{e+1}y^{-e-1}|\le6M_e(5/2)^{e+2}y^{-e-2}$, so $|R^{(e)}(y)|\ge\frac12|H_{e+1}|y^{-e-1}$ for $y\ge Y'_e$;
and $|q^{(e)}(y)-H_ey^e|\le\frac12|H_e|y^e$ for $y\ge Y_e$. For $k\ge k_e$ we have $y_k\ge\max(Y_e,Y'_e)$; combine with
Lemma~\ref{lem:double} and \eqref{eq:Pi}.
\end{proof}

The lower bound for $|R_k(t)|$ uses $H_{e+1}\ne0$; this is the second place where Lemma~\ref{lem:H} enters.

\section{A criterion}

\begin{lemma}\label{lem:A}
Let $\xi\in\RR$, $A,B\ge1$, $C>1$, $c_1,c_2,c_3>0$ and $N_0\ge1$. Suppose that for every integer $N\ge N_0$ there are
integers $p_N$, $q_N\ne0$ with
\[
|q_N|\le c_2A^N,\qquad c_1B^{-N}\le|q_N\xi-p_N|\le c_3C^{-N}.
\]
Then $\xi\notin\QQ$ and $\mu(\xi)\le\max\{1+\log A/\log C,\ \log(AB)/\log C\}$.
\end{lemma}

\begin{proof}
If $\xi=a/b$ then $0<|q_N\xi-p_N|$ forces $|q_N\xi-p_N|\ge1/b$, contradicting $q_N\xi-p_N\to0$. Given $a/b$ with $b$
large enough that $c_3C^{-N_0}\ge1/(2b)$, let $N\ge N_0$ be minimal with $c_3C^{-N}<1/(2b)$; then $N>N_0$, so
$c_3C^{-(N-1)}\ge1/(2b)$, that is, $C^N\le2c_3Cb$. If $aq_N\ne bp_N$, then
$|\xi-a/b|\ge\frac1{b|q_N|}-\frac1{2b|q_N|}\ge(2c_2bA^N)^{-1}\gg b^{-1-\log A/\log C}$. If $aq_N=bp_N$, then
$|\xi-a/b|=|q_N\xi-p_N|/|q_N|\ge(c_1/c_2)(AB)^{-N}\gg b^{-\log(AB)/\log C}$.
\end{proof}

\section{Proofs}

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
By Lemma~\ref{lem:G}(2) we may assume $t=a/s>2$. Fix an integer $M\ge2$ so large that $X^\lambda>s$, where
$\lambda=(M-1)/(M+1)$, and let $\mathcal E=\{M,\dots,2M\}$. By Lemma~\ref{lem:H}, $H_eH_{e+1}\ne0$ for all $e$. Let
$c_2=\max_{\mathcal E}2^{e+1}\kappa_X|H_e|$, $c_1=\min_{\mathcal E}2^{-e-2}|H_{e+1}|/s$,
$c_3=\max_{\mathcal E}6\kappa_XM_e(5/2)^{e+1}$, $k^*=\max_{\mathcal E}k_e$ and $N_0=2^{k^*}(M+1)$.

Let $N\ge N_0$. Choose $k$ with $2^k(M+1)\le N<2^{k+1}(M+1)$ (so $k\ge k^*$), put $n=\lfloor N/2^k\rfloor\in[M+1,2M+1]$,
$e=n-1\in\mathcal E$ and $N'=2^kn$. Then $N-2^k<N'\le N$, and since $2^{k+1}\le2N/(M+1)$,
\[
2^ke=N'-2^k>N-2^{k+1}\ge\lambda N .
\]
Let $q_N=s^{N'-1}q_k(t)$ and $p_N=s^{N'-1}p_k(t)$, built from this $e$; they are integers by Lemma~\ref{lem:double}.
By Lemma~\ref{lem:bounds}, $q_N\ne0$ and
\begin{align*}
|q_N|&\le c_2(sX)^{N'-1}\le c_2(sX)^N,\\
|q_NG(t)-p_N|&=s^{N'-1}|R_k(t)|\ge c_1s^{N'}X^{-N'}\ge c_1(X/s)^{-N},\\
|q_NG(t)-p_N|&\le c_3s^{N'}X^{-2^ke}\le c_3(X^\lambda/s)^{-N},
\end{align*}
using $2^ke+1\le N'\le N$ and $s<X$. Lemma~\ref{lem:A} with $A=sX$, $B=X/s$, $C=X^\lambda/s$ shows that $G(t)$ is
irrational and
\[
\mu(G(t))\le\max\Bigl\{1+\frac{\log s+\log X}{\lambda\log X-\log s},\ \frac{2\log X}{\lambda\log X-\log s}\Bigr\}.
\]
Letting $M\to\infty$ gives the claim, since both expressions tend to $2\log X/(\log X-\log s)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
Take $s=1$ in Theorem~\ref{thm:rational}: $\mu(G(t))\le2$, and $\mu\ge2$ for irrational numbers. (Explicitly, the
argument gives $\mu\le2(M+1)/(M-1)$ for every $M\ge2$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:S} and Corollary~\ref{cor:units}]
$V_{2n}=V_n^2-2(\varepsilon\bar\varepsilon)^n$. If $\varepsilon\bar\varepsilon=1$, then $\sum_n1/V_{2^n}=G(V_1)$ with
$|V_1|=|\varepsilon+\varepsilon^{-1}|>2$. If $\varepsilon\bar\varepsilon=-1$, then $V_1\ne0$ (otherwise $\bar\varepsilon=-\varepsilon$ and
$-\varepsilon^2=-1$, so $\varepsilon=\pm1$), $V_2=V_1^2+2\ge3$ and
$\sum_n1/V_{2^n}=1/V_1+G(V_2)$. Apply Theorem~\ref{thm:G}; rational shifts do not change $\mu$. For $V_{k2^n}$ replace
$\varepsilon$ by $\varepsilon^k$. Theorem~\ref{thm:S} is the case $\varepsilon=\varphi$, where
$S=1+G(3)$.
\end{proof}

\section{Remarks}

\begin{remark}[Where the argument must fail]
The doubling of Lemma~\ref{lem:double} uses only the functional equation, and it has analogues for many series with
larger exponent; in each case it is Lemma~\ref{lem:H} that fails.
\begin{enumerate}
\item $\xi_3=\sum_{n\ge0}1/L_{3^n}$ has $\mu(\xi_3)\ge3$: since $L_n\mid L_{3n}$, the partial sums have denominators
dividing $B_K=L_{3^{K-1}}$ and errors at most $2/L_{3^K}\le2B_K^{-3}$. The series $H(v)=\sum_m1/E_{3^m}(v)$,
$E_{3m}=E_m^3+3E_m$, $E_1=v$, satisfies $H(v)=1/v+H(v^3+3v)$ and admits a tripling analogue of
Lemma~\ref{lem:double}, but $H(1/u)=u+u^3-3u^5+9u^7-\cdots$ has $H_4=0$, and in computations its Hankel determinants
vanish on whole blocks of $e$, so no analogue of Lemma~\ref{lem:H} holds.
\item The rational number $\sum_{n\ge1}(L_{2^n}+1)/(L_{2^n}^2-4)=1$ (telescoping, from
$\frac1{w-2}-\frac1{w^2-4}=\frac{w+1}{w^2-4}$) comes from the same map $w\mapsto w^2-2$; here the relevant series is
$u/(1-2u)\equiv u\pmod2$, and $H_e=0$ for all $e\ge2$.
\item The Duverney--Shiokawa number $\gamma=\sum_{n\ge0}(-4)^n/(L_{2^{n+1}}-2)$, with $\mu(\gamma)=3$ \cite{DS20}, satisfies
$\Gamma(w)=1/(w-2)-4\Gamma(w^2-2)$ for $\Gamma(w)=\sum_m(-4)^m/(D_{2^m}(w)-2)$, and the doubling runs with an extra
factor $4^k$. Its $u$-series is $\equiv u\pmod2$, and computation shows that $H_e\ne0$ only for
$e\in\{1,3,5,11,21,43,85\}$ in the range $e<150$: no two consecutive $e$ occur.
\end{enumerate}
\end{remark}

\begin{remark}
For rational $t=a/s$ with $s\ge2$ we do not know whether the bound of Theorem~\ref{thm:rational} can be improved;
the method loses the factor $s^{N}$ coming from the denominators. Other values
of the reciprocal Mahler functions $f(1/z)=f(z)$ at units, transported to integers by $w=z+1/z$, can be treated in the
same way whenever the descended Laurent series has a Hankel non-vanishing statement of the type of Lemma~\ref{lem:H}.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}